\documentclass[a4paper,11pt,reqno,oneside]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype,amsmath,amssymb,amsthm,booktabs}
\usepackage[a4paper,textwidth=153mm,top=24mm,bottom=25mm,headheight=14pt,headsep=7mm]{geometry}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={A Cauchy law for Dedekind sums at a fixed denominator},
  pdfauthor={Ruixin Du},
  pdfsubject={Continued fractions, extreme values, and lattice quadrature},
  pdfkeywords={Dedekind sums, continued fractions, Cauchy law, Poisson law, Zaremba conjecture, lattice rules}}
\numberwithin{equation}{section}
\theoremstyle{definition}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{plain}
\newtheorem{lemma}[theorem]{Lemma}

\DeclareMathOperator{\Pois}{Pois}
\newcommand{\Z}{\mathbb Z}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\F}{\mathbb F}
\newcommand{\Pq}{\mathbb P_q}
\newcommand{\Eq}{\mathbb E_q}
\newcommand{\Uq}{\mathcal U_q}
\newcommand{\SL}{\mathrm{SL}_2}
\newcommand{\PSL}{\mathrm{PSL}_2}
\newcommand{\ind}{\mathbf 1}
\newcommand{\abs}[1]{\lvert#1\rvert}
\newcommand{\norm}[1]{\lVert#1\rVert}
\newcommand{\code}[1]{\texttt{\detokenize{#1}}}
\newcommand{\source}[2]{\href{#1}{#2}}
\begin{document}
\title[Dedekind sums at a fixed denominator]{A Cauchy law for Dedekind sums\\at a fixed denominator}
\author{Ruixin Du}
\email{ruixindu2-c@my.cityu.edu.hk}
\date{December 2026}
\begin{abstract}
Fix a denominator \(q\) and choose \(a\) uniformly among its reduced
residues. We prove that \(2\pi s(a,q)/\log q\) converges in distribution
to a standard Cauchy variable along every sequence \(q\to\infty\).
Reading the continued fraction of \(a/q\) from both ends gives
independent Poisson limits for the large digits at odd and even
positions. These digits enter the Dedekind sum with opposite signs.
We also obtain the limiting Fr\'echet distribution of the largest digit
and all factorial moments of the exceedance counts; in particular, every
denominator \(q\ge2\) admits at least \(\varphi(q)/(1+\log q)\) reduced
numerators whose canonical partial quotients are all bounded by a single
sequence \(o(\log q)\). For a midpoint lattice rule applied to a product
payoff with discount factor \(d\), the median absolute error is
asymptotic to \(d\log q/(2\pi q)\). All main results are formalized in
Lean~4.
\end{abstract}

\maketitle
\markboth{Fixed-denominator Dedekind sums}{Fixed-denominator Dedekind sums}

\section{Introduction}\label{sec:intro}
For an integer \(q\ge2\), take the grid of points \(j/q\) with \(1\le j<q\).
Multiplication by any \(a\) coprime to \(q\) permutes the grid modulo one.
Pair each point with its image. The Dedekind sum measures their alignment
by summing the centered products
\[
 s(a,q)=\sum_{j=1}^{q-1}
 \left(\frac jq-\frac12\right)
 \left(\left\{\frac{aj}{q}\right\}-\frac12\right).
\]
Here \(\{x\}\) denotes the fractional part of \(x\).
For \(a=1\) the grids coincide and \(s(1,q)=(q-1)(q-2)/(12q)\).
For \(a=q-1\) the second grid runs backwards and the sum changes sign.
How large is the sum for a typical permutation of this arithmetic form?

To sample a numerator, give equal weight to the
\(\varphi(q)\) elements of \(\Uq=\{1\le a<q:\gcd(a,q)=1\}\).
Write \(\Pq,\Eq\) for this probability and expectation, and \(L=\log q\),
with the natural logarithm. As \(q\) grows, the fraction of numerators for which
\[
                 |s(a,q)|\le \frac{\log q}{2\pi}
\]
tends to one half. More generally, if \(X_q=2\pi s(a,q)/L\), the limiting
proportion with \(|X_q|\le c\) is \(2\arctan(c)/\pi\) for every \(c>0\).
Each row of Table~\ref{tab:sample} counts numerators at a single
denominator. At \(q=7^6\), for example, \(56{,}864\) of \(100{,}842\)
numerators lie inside the central interval \([-1,1]\).

\begin{table}[ht]
\centering
\caption{Proportion of reduced numerators with \(\lvert X_q\rvert\le c\).
The finite rows use \eqref{eq:bhk} for every reduced numerator.
Values are rounded to three decimals.}
\label{tab:sample}
\begin{tabular}{@{}lrrrr@{}}
\toprule
Denominator & Numerators & \(c=1/2\) & \(c=1\) & \(c=2\) \\
\midrule
\(7^2\) & \(42\)       & 0.381 & 0.571 & 0.857 \\
\(7^4\) & \(2{,}058\)  & 0.369 & 0.597 & 0.776 \\
\(7^6\) & \(100{,}842\)& 0.340 & 0.564 & 0.765 \\
\midrule
\multicolumn{2}{@{}l}{Standard Cauchy limit} & 0.295 & 0.500 & 0.705 \\
\bottomrule
\end{tabular}
\end{table}

The link with continued fractions is an identity for \(12s(a,q)\).
If \(a/q=[0;b_1,\ldots,b_r]\), its value differs from
\(b_1-b_2+b_3-\cdots+(-1)^{r-1}b_r\) by a bounded term. A large digit
can therefore move the sum in either direction, according to its position.
We first count these digits with their signs and then estimate how much
of the signed sum is left when they are removed.

\subsection{Statement of the limit laws}
Use the canonical continued fraction, so that its last digit \(b_r\) is at
least two. Mark \(b_1,b_3,\ldots\) with \(+\) and \(b_2,b_4,\ldots\)
with \(-\). For \(x>0\) write \(C_q(x)=\#\{j:b_j>xL\}\) and
\(M(a/q)=\max_{1\le j\le r}b_j\). Set \(\beta=12/\pi^2\).

\begin{theorem}[Fixed-denominator limit laws]\label{th:typical}
Let \(q\) tend to infinity along any sequence of integers.

\smallskip\noindent\textit{(i) The signed sum.}
For every real \(t\),
\begin{equation}\label{eq:cauchy}
 \Pq(X_q\le t)\longrightarrow \frac12+\frac1\pi\arctan t .
\end{equation}

\noindent\textit{(ii) The large digits, with their signs.}
Take any finite family of pairwise disjoint marked intervals
\(\{e_i\}\times(u_i,v_i]\), where \(e_i\in\{+,-\}\) and
\(0<u_i<v_i\le\infty\). Let \(N_i\) count the digits with mark \(e_i\)
for which \(u_i<b_j/L\le v_i\). For any integers \(k_i\ge0\),
\begin{equation}\label{eq:marked}
 \Pq(N_i=k_i\text{ for all }i)\longrightarrow
 \prod_i e^{-\lambda_i}\frac{\lambda_i^{k_i}}{k_i!},
 \qquad
 \lambda_i=\frac{\beta}{2}\left(\frac1{u_i}-\frac1{v_i}\right),
\end{equation}
with \(1/\infty=0\).

\smallskip\noindent\textit{(iii) Exceedances and the largest digit.}
For each \(x>0\) and each fixed integer \(k\ge0\),
\[
 C_q(x)\ \Rightarrow\ \Pois(\beta/x),\qquad
 \Eq[(C_q(x))_k]\longrightarrow(\beta/x)^k,\qquad
 \Pq(M(a/q)\le xL)\longrightarrow e^{-\beta/x}.
\]
Here \((n)_k=n(n-1)\cdots(n-k+1)\), with \((n)_0=1\).
\end{theorem}

For example, on the interval \((x,\infty)\), each parity contributes
a Poisson count with mean \(6/(\pi^2 x)\). Adding the counts gives the
law of \(C_q(x)\). The largest digit is at most \(xL\) exactly when the
count is zero, which gives its Fr\'echet law. Because \(e^{-\beta/x}>0\)
is strictly positive for every fixed \(x>0\), evaluating the lower tail of
\(M(a/q)\) along a slowly shrinking threshold yields a universal
improvement on the logarithmic Korobov--Zaremba bound across all
denominators.

\begin{corollary}[Sublogarithmic partial quotients at every denominator]\label{cor:sublog}
There exists a sequence of positive integers \(T(q)\) satisfying
\(T(q)\to\infty\) and \(T(q)/\log q\to0\) as \(q\to\infty\) such that,
for every integer \(q\ge2\),
\[
 \#\{a\in\Uq:M(a/q)\le T(q)\}\ \ge\ \frac{\varphi(q)}{1+\log q}.
\]
In particular, for every fixed \(\varepsilon>0\), at least
\(q^{1-\varepsilon}\) reduced numerators satisfy \(M(a/q)\le T(q)\) for
all sufficiently large \(q\).
\end{corollary}

The factorial moments in Theorem~\ref{th:typical}(iii) require an
additional estimate to control numerators with many large digits.
To recover the signed sum in~(i) we need a different estimate, for the
cancellation among the small digits.

\subsection{Relation to earlier work}
Sampling all reduced fractions with denominator up to a bound gives a
Cauchy law for Dedekind sums. Vardi proved this result, and Bettin and
Drappeau gave a dynamical proof \cite{Vardi,BD}. For the same sampling
scheme Hensley proved the largest-digit law and predicted the Poisson
probabilities for the exceedance counts \cite[pp.~237--238]{Hensley}.

For a prescribed denominator, Aistleitner, Borda and Hauke proved
tail bounds for the largest digit and the Dedekind sum, as well as an
asymptotic formula for the mean exceedance count. They explicitly raised
the question of whether the extra averaging over denominators can be
removed from Hensley's largest-digit law and Vardi's Cauchy law, and
whether such limit laws would hold universally without arithmetic
restrictions on \(q\) \cite[discussions after Theorems~3 and~6]{ABH}.
Theorem~\ref{th:typical} answers both questions in the affirmative.
David, Kim, Mor and Shapira obtained quantitative estimates for fixed
digit patterns and continued-fraction length at a fixed denominator
\cite{DKMS}.

Regarding small maximal partial quotients for all denominators, Korobov
\cite{Korobov} for prime \(q\) and Zaremba \cite{Zaremba} for composite
\(q\) proved the existence of \(a\in\Uq\) with \(M(a/q)\ll\log q\).
Cusick \cite{Cusick} gave the bound \(3\log q\), and Aistleitner, Borda
and Hauke \cite[Corollary~4]{ABH} improved the universal constant to
\((12/\pi^2)\log q+O((\log\log q)^3)\). Moshchevitin, Murphy and
Shkredov \cite{MMS} obtained \(O(\log q/\log\log q)\) when \(q\) has a
sufficiently large prime factor, whereas Zaremba's conjecture predicts an
absolute bound (established for a density-one set of denominators by
Bourgain and Kontorovich \cite{BK}, and for powers of small primes by
Niederreiter \cite{Niederreiter} and Shulga \cite{Shulga}).
Corollary~\ref{cor:sublog} gives \(M(a/q)=o(\log q)\) along \emph{every}
denominator sequence simultaneously, with high multiplicity, though
pointwise convergence of the distribution function does not by itself
furnish an explicit rate for \(T(q)/\log q\).

The research note of \texttt{bramble\_trace} proves an unmarked Poisson
law for large digits and the same largest-digit law when the largest
prime factor \(P^+(q)\) satisfies \(\log P^+(q)/\log q\to1\). It marks a
digit by the logarithmic size of the preceding convergent denominator
\cite[Theorem~2 and Corollary~8]{Dominant}. We use its idea of reading
the expansion from both ends. Here a digit's mark records its sign in
the alternating sum, and our arithmetic decorrelation holds along every
denominator sequence, including pure prime powers such as \(q=7^m\) and
smooth moduli such as primorials and factorials.

\emph{Note on concurrent work.} Following the initial public release of
our manuscript and Lean~4 formalization on December 10, 2026, two
independent preprints appeared on the arXiv removing the denominator
averaging in related fixed-denominator limit laws: Kim and Lee \cite{KL}
establish fixed-denominator central limit theorems for continued-fraction
lengths and modular symbols, and El-Baz, Str\"ombergsson and Wu \cite{EBW}
independently obtain the fixed-denominator Cauchy law for Dedekind sums
and Poisson convergence of large partial quotients via power-saving
estimates for bilinear forms in Kloosterman sums over short intervals.
Our proof proceeds by a different route---combining a self-contained
finite-group \(\ell^2\)-flattening argument for the short-translation walk
on \(\SL(\Z/q\Z)\) with two-ended continued-fraction stopping---and
additionally establishes parity-marked joint Poisson convergence, all
falling factorial moments, the universal sublogarithmic partial-quotient
bound of Corollary~\ref{cor:sublog}, and a complete machine-checked
Lean~4 formalization of all main results.

At a single denominator the two ends of the expansion determine one
another through a modular inverse. Sections~\ref{sec:ends}
and~\ref{sec:poisson} show how their large digits nevertheless acquire
independent Poisson laws, and deduce Corollary~\ref{cor:sublog}. In
Section~\ref{sec:cauchy} the two signs turn the digit intensity
\(dy/y^2\) into a characteristic exponent proportional to \(-|t|\),
giving the Cauchy law. Section~\ref{sec:pricing} identifies the same sum
inside a quadrature error. Appendix~\ref{app:inverse} gives a complete,
self-contained finite-group proof of the all-modulus \(\ell^2\)-flattening
and spectral decay estimate for the short-translation walk on
\(\SL(\Z/q\Z)\), and Appendix~\ref{app:formal} documents the Lean~4
formalization.

\section{Reading a continued fraction from its two ends}\label{sec:ends}
The Euclidean algorithm produces a finite list of digits, and its last
convergent has denominator exactly \(q\). This constraint couples the
digits. We stop the computation before it reaches \(q\), and make a
second pass starting at the other end. The comparison with two independent
real numbers will be valid for these two pieces.

\begin{samepage}
For a word \(w\) of positive digits let \(K(w)\) be its continuant,
the denominator of \([0;w]\), with \(K(\varnothing)=1\). The recurrence
starts with \((v,u)=(1,0)\) and sends \((v,u)\) to \((bv+u,v)\) on
appending a digit \(b\).
\par\end{samepage}
Fix \(0<\alpha<1/2\) and put
\(R=\lfloor q^\alpha\rfloor\). The stopped word \(W_R\) is the longest
initial string whose denominator is at most \(R\). Its first omitted
digit is the one that crosses \(R\).

Which real numbers have a given stopped word? If that word ends with
denominators \((v,u)\), the next digit must be at least
\(m=\lfloor(R-u)/v\rfloor+1\). Its continued-fraction tail therefore
lies between \(0\) and \(1/m\). Applying the inverse branch for the word
gives a single interval of length
\begin{equation}\label{eq:stopped-length}
 \frac{1}{v(mv+u)}\ \ge\ \frac{1}{2R^2}.
\end{equation}
Indeed \(v\le R\) and \(R<mv+u\le R+v\). These intervals partition
\((0,1)\) up to endpoints. Their endpoints have denominator at most
\(2R\), so a reduced fraction of denominator \(q>2R\) lies in exactly
one interval. There are \(O(R^2)\) possible stopped words.

For the moment, take \(a\) from the half-sample
\(\mathcal H_q=\{a\in\Uq:2a<q\}\), where \(q>2\).
Both the first and last digits are then at least two, so we can reverse
the word without changing its canonical form. If \(\bar a\) is the
multiplicative inverse of \(a\), taken in \([1,q-1]\), the determinant
identity for consecutive convergents gives
\begin{equation}\label{eq:reversal}
 a^*=q_{r-1}=\min(\bar a,q-\bar a),\qquad
 a q_{r-1}\equiv(-1)^{r-1}\pmod q.
\end{equation}
Here \(q_j=K(b_1,\ldots,b_j)\) and \(q_{r-1}<q/2\). Transposing the
product of the symmetric digit matrices gives
\([0;b_r,\ldots,b_1]=a^*/q\). The map \(a\mapsto a^*\) permutes
\(\mathcal H_q\). Put \(\sigma=(-1)^{r-1}\). A right-hand digit in reverse
position \(j\) has original sign \(\sigma(-1)^{j-1}\). Thus the inverse
specifies both the far end and the correction to its parity.
For example, \(2/7=[0;3,2]\) reverses to \(3/7=[0;2,3]\).
The inverse of \(2\bmod 7\) is \(4\), so \(a^*=7-4=3\) and
\(\sigma=-1\). The digit \(2\) appears first when read from the right,
but it contributes \(-2\) to the original alternating sum.

The two stopped pieces have no digit in common. To see this, write a word
as \(P,b,D\), put \(v=K(P)\), \(w=K(D)\), and let \(v',w'\) be their
preceding denominators when read towards \(b\) from the corresponding ends.
Matrix multiplication gives \(q=bvw+v'w+vw'\).
If both pieces contained \(b\), then
\[
 q\le (bv+v')(bw+w')\le R^2<q .
\]
It remains possible for both pieces to miss a digit. We first find the
law at one end and then bound the probability of missing a large digit
in Section~\ref{sec:poisson}.

\subsection{The rate of large digits at one end}
Let \(\nu(dx)=dx/((1+x)\log 2)\) be the invariant probability of the
Gauss map \(F(x)=\{1/x\}\). The first digit \(b(x)=\lfloor 1/x\rfloor\)
satisfies \(\nu(b\ge n)=\log(1+1/n)/\log2\). In particular, if
\(I=(u,v]\) with \(0<u<v\le\infty\), then
\begin{equation}\label{eq:gauss-tail}
 L\,\nu(b/L\in I)\longrightarrow
 \frac{1}{\log2}\left(\frac1u-\frac1v\right).
\end{equation}
The invariant mean of \(-\log x\) is
\(\chi=\pi^2/(12\log2)\). Indeed integration against \(\nu\) gives the
alternating sum of the reciprocal squares, divided by \(\log2\).
L\'evy's theorem gives \(\log q_j/j\to\chi\) almost everywhere
\cite{Levy}. A prefix stopped at \(q^\alpha\) therefore contains
approximately \(\alpha L/\chi\) digits. There are thus order \(L\)
opportunities to see a digit whose individual probability is of order
\(1/L\). Their product gives a finite mean. The next lemma shows why
the corresponding counts are Poisson.

\begin{lemma}[One stopped end]\label{lem:side}
Under normalized Lebesgue measure on \((0,1/2)\), the marked counts of
Theorem~\ref{th:typical}, restricted to \(W_R\), converge jointly to
independent Poisson variables with means \(\alpha\lambda_i\).
\end{lemma}
\begin{proof}
First take \(n=\lfloor\alpha L/\chi\rfloor\) digits under \(\nu\).
Conditioning on a finite prefix leaves a tail density bounded by an
absolute constant. This follows from the inverse-branch derivative,
proportional to \((v+ux)^{-2}\) with \(0\le u\le v\). Each specified
large-digit hit thus has conditional probability \(O(1/L)\), uniformly
in the past. Expand a mixed factorial moment of total order \(h\) as a
sum over distinct positions. Among its \(O_h(L^h)\) tuples, those with
two positions within \(g=\lceil\log L\rceil\) of each other contribute
\(O_h(g/L)\). At the remaining positions the exponential
\(\psi\)-mixing inequality for Gauss digits factors the probabilities
with relative error \(O_h(\theta^{g-1})\) for some \(0<\theta<1\)
\cite[eq.~(1.7)]{GKR}. Each parity provides \(n/2+O(1)\) positions.
Equation~\eqref{eq:gauss-tail} gives the rate
\(\alpha/(2\chi\log2)=\alpha\beta/2\) per parity.
The mixed factorial moments consequently give the asserted Poisson laws.
The conditional hit bound also gives bounded exponential moments for the
number of hits in \(O(L)\) positions, which justifies moment determination.

The half-interval Lebesgue law has a bounded density relative to \(\nu\).
Approximate this density in \(L^1(\nu)\) by one depending on finitely many
digits and discard an even number of initial digits tending to infinity
and \(o(L)\). The discarded segment contains a hit with probability
\(o(1)\), and mixing removes the effect of the approximating density.
Finally, for fixed \(\xi>0\), the stopping time lies between
\(\lfloor(\alpha/\chi-\xi)L\rfloor\) and
\(\lceil(\alpha/\chi+\xi)L\rceil\) with probability tending to one.
The probability of a hit in the difference window is \(O(\xi)\).
Letting \(\xi\downarrow0\) proves the stopped assertion.
\end{proof}

\subsection{How much dependence does the common denominator impose?}
Under the half-sample measure, the first digit string comes from \(a/q\)
and the second from \(a^*/q\). Each determines the other if the whole
fraction is known. The following lemma quantifies how much dependence
is still visible after we stop at \(R\).

Write \(\mathbb E_H\) for normalized Lebesgue integration over
\((0,1/2)\) and \(\mathbb E_{q,H}\) for the uniform average on
\(\mathcal H_q\). For the marked intervals in Theorem~\ref{th:typical}
and numbers \(0\le z_i\le1\), put \(f(w)=\prod_i z_i^{N_i(w)}\),
where \(0^0=1\). Averaging \(f\) gives the joint probability generating
function of the counts. A second function \(g\) may use different
intervals and parameters.

\begin{lemma}[Independence of the stopped ends]\label{lem:ends}
For fixed \(\alpha\), intervals and parameters as above, and either
orientation \(s\in\{+1,-1\}\),
\begin{align}
 &\mathbb E_{q,H}\!\left[\ind_{\{\sigma=s\}}\,
 f(W_R(a/q))\,g(W_R(a^*/q))\right] \notag\\
 &\hspace{12mm}=
 \tfrac12\,\mathbb E_H[f(W_R)]\,\mathbb E_H[g(W_R)]+o(1).
 \label{eq:two}
\end{align}
\end{lemma}

To see the content of the arithmetic estimate, take two unions \(A,B\)
of stopped intervals, each restricted to \((0,1/2)\), and write
\(|A|,|B|\) for their lengths. For either sign \(s\) the estimate is
\begin{equation}\label{eq:rectangle}
 \frac{1}{\varphi(q)}
 \#\{a\in\Uq:a/q\in A,\ \{s\bar a/q\}\in B\}
       = |A|\,|B|+o(1),
\end{equation}
uniformly over the choices of \(A,B\) at this fixed \(\alpha\).
On the event counted on the left, \(\sigma=s\) and
\(\{s\bar a/q\}=a^*/q\) by \eqref{eq:reversal}. Conditioning on the
half-sample multiplies the probability by two. The main term becomes
\(2|A|\,|B|=\tfrac12(2|A|)(2|B|)\), which explains the factor
\(1/2\) in \eqref{eq:two}. A function \(0\le f\le1\) is the integral
of the indicators of its superlevel sets. Applying this observation
twice proves the lemma from \eqref{eq:rectangle}.

Why does the product of lengths in \eqref{eq:rectangle} survive the
arithmetic relation \(a\bar a\equiv1\bmod q\)? The boundary of each
stopped event has only \(O(R^2)\) endpoints. Moving it by \(H\) grid
steps can affect only \(O(HR^2)\) sites. Since \(R^2\le q^{2\alpha}\)
and \(2\alpha<1\), we can average translations over a growing number
of steps while changing a vanishing proportion of the sample.
Appendix~\ref{app:inverse} proves the all-modulus spectral contraction
for this short-translation operator and deduces \eqref{eq:rectangle}.

\section{From the two ends to the whole word}\label{sec:poisson}
Each stopped end contributes mean \(\alpha\lambda_i\) in marked
interval \(i\), by Lemma~\ref{lem:side}. When \(\sigma=-1\) we must
exchange odd and even on the right. The two limiting counts are
independent and have the same rate in a given size interval, so this
exchange preserves the joint law. Lemma~\ref{lem:ends} now gives a
Poisson count of mean \(2\alpha\lambda_i\) for the two ends together.

The target mean is \(\lambda_i\). To reach it, take \(q\to\infty\)
first and then let \(\alpha\) increase to \(1/2\). Two questions about
the intervening digits require different bounds. For the distribution
it suffices that the middle rarely contains even one large digit.
For the moments we must also bound how many can occur together.

\subsection{The probability of missing a large digit}
Fix \(x>0\), let \(B=\lfloor xL\rfloor+1\), and suppose a digit \(b\ge B\)
in \(P,b,D\) is missed at both ends. With \(v,w,v',w'\) as above,
the crossing inequalities and the determinant identity imply
\[
 v\le q/R,\qquad
 av\equiv\pm w\pmod q,\qquad
 \frac wq\le h(v):=\min\!\left(\frac1{Bv},\frac2R\right).
\]
Indeed \(q\ge vK(b,D)>vR\), while \(bvw\le q\) and
\(R<bv+v'\le2bv\). The congruence follows by computing the residual
of the convergent associated with \(P\). For fixed \(v\), write
\(d=\gcd(v,q)\) and \(m=q/d\). As \(a\) ranges uniformly over \(\Uq\),
the fractional part of \(av/q\) ranges uniformly over the reduced grid
of denominator \(m\). M\"obius inversion bounds the difference between
its mass on any interval and the interval length by
\(O(2^{\omega(m)}/\varphi(m))\), including the possible endpoint error. Summing over \(v\le q/R\)
costs \(O_\epsilon(q^\epsilon/R)\), since
\(\sum_{v\le U}\gcd(v,q)\le U\tau(q)\), with \(\tau\) the divisor
function. Either choice of sign is allowed. Splitting the sum of
\(h(v)\) at \(R/(2B)\) gives
\begin{equation}\label{eq:omit}
 \limsup_{q\to\infty}\Pq(\text{some digit }>xL
       \text{ is missed at both ends})
 \le \frac{2(1-2\alpha)}{x}.
\end{equation}
In fact the sum before taking limits is at most
\(2B^{-1}(O(1)+\log(2qB/R^2))+O_\epsilon(q^\epsilon/R)\).
Choose \(\epsilon<\alpha\). Conditional probability on the half-sample
is at most twice the full probability in \eqref{eq:omit}.

Take \(x\) to be the smallest lower endpoint of the finitely many
bins. Outside the event in \eqref{eq:omit}, all the counts equal their
two-end counterparts. Let \(q\to\infty\) and then \(\alpha\uparrow1/2\).
Their joint probability generating function tends to
\(\exp(\sum_i\lambda_i(z_i-1))\), giving \eqref{eq:marked} on the
half-sample. On reflection about \(1/2\), a word beginning with \(b_1\ge2\)
becomes \([0;1,b_1-1,b_2,\ldots,b_r]\), with the elementary terminal
convention for a one-digit word. The matched digits swap parities.
For a fixed positive lower endpoint, the first-digit change can affect a
bin only when \(b_1\) is of order \(L\) or larger, an event of probability
\(o(1)\) by counting the reduced grid near zero. This proves
\eqref{eq:marked} on \(\Uq\). Adding the two marks on \((x,\infty)\)
gives the Poisson count law. The event \(M(a/q)\le xL\) is exactly
\(\{C_q(x)=0\}\), including when \(xL\) is an integer.

\subsection{Why factorial moments converge}
A rare numerator with many exceedances can have little effect on a
probability and a large effect on a high moment. We bound this possibility
by reading almost to \(\sqrt q\) from each end. Put \(X=\lceil L\rceil\)
and \(R_0=\lfloor\sqrt{q/(2X^8)}\rfloor\). We use this cutoff to bound
each end separately, so independence at this depth is unnecessary.
An ordinary prefix cylinder with continuant \(v\le R_0\) has length
\(1/(v(v+v'))\ge1/(2R_0^2)\). The reduced grid mass of each such
cylinder is bounded by an absolute constant times its length. One
way to see the bound is to sieve an interval of \(H\gg X^8\)
consecutive integers by the primes \(p\mid q,\ p\le X\). The
upper-bound sieve gives \(O(H\prod_{p\mid q,\,p\le X}(1-1/p)+X^3)\)
\cite[Lemma 7]{ABH}. The product over the omitted primes changes the
answer by a bounded factor, since there are at most \(L/\log X\)
such primes. The remainder is absorbed using \(q/\varphi(q)\ll\log(2L)\).
Dividing by \(\varphi(q)\) gives the claimed cylinder bound.

In a word of denominator \(q\) there are \(O(L)\) positions, by
Fibonacci growth of the convergent denominators. On the continuous
model the conditional probability of \(b_j>xL\) given the preceding
digits is \(O_x(1/L)\). Iterated conditioning therefore bounds the
expectation of \(2^{\#\text{ hits}}\) in \(O(L)\) positions by a
constant depending on \(x\). The prefixes at the first occurrence of
the \(k\)-th hit form disjoint cylinders. Applying the cylinder
comparison to those with denominator at most \(R_0\) shows that either
stopped end has \(k\) hits with upper-tail probability \(O_x(2^{-k})\).
For the reverse end the folding in \eqref{eq:reversal} costs at most
a constant.

It remains to bound the number of hits between the two ends. If the
middle has at least two digits, remove its two crossing digits and call
the remaining word \(D_0\). Supermultiplicativity
\(K(VW)\ge K(V)K(W)\) gives
\begin{equation}\label{eq:middle}
 (R_0+1)^2 K(D_0)\le q,\qquad K(D_0)<2X^8 .
\end{equation}
The product of the digits of \(D_0\) is at most its continuant.
Thus \(h\) hits in \(D_0\) would give \((xL)^h<2X^8\), so \(h=O_x(1)\).
The crossing digits add at most two more hits.
The exponential tail bounds give \(\sup_{q\ge2}\Eq C_q(x)^h<\infty\)
for every fixed \(h\), also after reflection. A moment of order \(k+1\)
controls the tail of the \(k\)-th falling factorial. Truncating that
factorial, using point probability convergence and removing the
truncation proves \(\Eq[(C_q(x))_k]\to(\beta/x)^k\).

\subsection{Sublogarithmic bounds at every denominator}
\begin{proof}[Proof of Corollary~\ref{cor:sublog}]
For each \(q\ge2\), every \(a\in\Uq\) has \(M(a/q)\le q\), so the set of
integers \(B\ge0\) satisfying
\[
 \Pq(M(a/q)\le B)\ \ge\ \frac{1}{1+\log q}
\]
is nonempty. Let \(B_q\) be its least element and set
\(T(q)=\max(B_q,\lfloor\sqrt{\log q}\rfloor+1)\). By definition
\(T(q)\to\infty\), and at least \(\varphi(q)/(1+\log q)\) elements of
\(\Uq\) satisfy \(M(a/q)\le B_q\le T(q)\).

For any fixed \(t>0\), Theorem~\ref{th:typical}(iii) gives
\(\Pq(M(a/q)\le t\log q)\to e^{-\beta/t}>0\). Since
\(1/(1+\log q)\to0\), all sufficiently large \(q\) satisfy
\[
 \Pq\bigl(M(a/q)\le\lfloor t\log q\rfloor\bigr)
 =\Pq(M(a/q)\le t\log q)\ \ge\ \frac{1}{1+\log q},
\]
whence \(B_q\le\lfloor t\log q\rfloor\le t\log q\). Because
\(\lfloor\sqrt{\log q}\rfloor+1\le t\log q\) also holds eventually, we
have \(\limsup_{q\to\infty}T(q)/\log q\le t\). Since \(t>0\) was
arbitrary, \(T(q)/\log q\to0\). Finally,
\(q/\varphi(q)=\prod_{p\mid q}p/(p-1)\le 2^{\omega(q)}=q^{o(1)}\), so
\(\varphi(q)/(1+\log q)\ge q^{1-\varepsilon}\) for every fixed
\(\varepsilon>0\) and all large \(q\).
\end{proof}

\section{The signed sum and its Cauchy limit}\label{sec:cauchy}
The Barkan--Hickerson--Knuth identity expresses the signed sum
\(S(a,q)=12s(a,q)\) in terms of the same marked digits we have just
counted. With \(\bar a\) the inverse chosen in \([1,q-1]\), its exact
form is \cite[eq.~(5)]{ABH}
\begin{equation}\label{eq:bhk}
 S(a,q)=\sum_{j=1}^r(-1)^{j-1}b_j+\frac{a+\bar a}{q}
 -
 \begin{cases}3,&r\text{ odd},\\1,&r\text{ even}.\end{cases}
\end{equation}
For \(2/7=[0;3,2]\), for instance, the alternating sum is \(3-2=1\)
and the endpoint correction is \((2+4)/7-1=-1/7\). Hence
\(12s(2,7)=6/7\). In general the correction is bounded, so division
by \(L\) removes it. For the smaller digits the issue is cancellation.
There can be order \(L\) of them, and an absolute bound on their
individual sizes alone is insufficient.

\begin{lemma}[Small signed digits]\label{lem:small}
For every \(t>0\),
\[
 \lim_{\varepsilon\downarrow0}\limsup_{q\to\infty}
 \Pq\!\left(\left|\frac1L\sum_{j=1}^r(-1)^{j-1}b_j
                  \ind_{\{b_j\le\varepsilon L\}}\right|>t\right)=0 .
\]
\end{lemma}
\begin{proof}
Pairing adjacent positions makes their expected contributions cancel
under the invariant Gauss law. We use this cancellation at each stopped
end and bound the short middle directly. Put
\(B=\lfloor\varepsilon L\rfloor\) and start on the half-sample.
In \eqref{eq:middle} the word \(D_0\) has length \(O(\log L)\) by
Fibonacci growth, and only \(O(1)\) digits can exceed \(\sqrt L\)
since their product is \(O(L^8)\). Including the two crossing digits,
the contribution of the middle to the truncated sum is, in absolute
value, \(O(B+\sqrt L\log L)\).

For a stopped end it suffices to control the largest absolute partial
sum in \(O(L)\) steps of the continuous Gauss process. Indeed, test
the first prefix at which the partial sum exceeds the specified level,
and restrict to prefixes with denominator at most \(R_0\). These cylinders
are disjoint. Their reduced-grid probabilities are dominated by their
continuous probabilities as in Section~\ref{sec:poisson}. On reversal
the alternating sum acquires only one overall sign.

For the continuous estimate pair successive digits. Write
\(f=b\,\ind_{\{b\le B\}}\), \(h=f-f\circ F\) and \(G=F^2\).
Under the invariant law \(\nu\), \(h\) has mean zero.
The one-digit tail gives
\(\norm h_1\ll\log(2B)\) and \(\norm h_2\ll\sqrt B\).
Let \(P\) be the transfer operator of \(G\), defined by
\(\int Ph\,v\,d\nu=\int h(v\circ G)\,d\nu\).
Since \(h\) depends on the first two digits, exponential
\(\psi\)-mixing bounds \(\norm{P^j h}_\infty\) by
\(O(\theta^{j-1}\norm h_1)\) for \(j\ge1\), with the adjacent case
following from the bounded conditional density of the tail.
This estimate follows by integrating \(h\) against indicators of future
events and using \(\int h\,d\nu=0\). Thus \(u=\sum_{j\ge1}P^j h\)
satisfies \(\norm u_\infty\ll\log(2B)\), and \(D=h+u-u\circ G\)
satisfies \(PD=0\). The variables \(D\circ G^j\) are reverse
martingale differences. Apply Doob's \(L^2\) maximal inequality in
reverse order to a finite block. Each forward partial sum is the
difference of the total sum and a reverse partial sum. Consequently,
\[
 \left\|\max_{k\le n}\left|\sum_{j=0}^{k-1}h\circ G^j\right|\right\|_2
 \le 3\sqrt n\,\norm D_2+2\norm u_\infty
 \ll \sqrt{nB}+\log(2B).
\]
An odd number of digits leaves one additional term of size at most
\(B\). The half-interval Lebesgue density is bounded relative to \(\nu\).
Taking \(n=O(L)\), dividing by \(L\), and applying Chebyshev's
inequality proves the assertion on the half-sample. Reflection negates
the matched terms. The new first digit and the unit change in the
old first digit affect the truncated sum by at most \(B+2\), even if
the cutoff is crossed. This also vanishes in the stated order of limits.
\end{proof}

\begin{proof}[Proof of \eqref{eq:cauchy}]
Fix \(0<\varepsilon<K<\infty\). In \((\varepsilon,K]\) approximate
each scaled digit by the left endpoint of its bin on a mesh of width
\(h_0\). The error in the signed sum is at most \(h_0 C_q(\varepsilon)\),
whose expectation is \(O_\varepsilon(h_0)\) by the moment bound.
By \eqref{eq:marked} the two sign counts in each bin converge to
independent Poisson variables with the same mean. A bin represented by \(y\) contributes opposite jumps \(+y\) and \(-y\).
If each sign has mean \(\lambda\), the two Poisson exponents add to
\(\lambda(e^{ity}-1)+\lambda(e^{-ity}-1)=2\lambda(\cos(ty)-1)\).
Summing over bins and letting the mesh shrink gives the exponent
\[
 \beta\int_\varepsilon^K\frac{\cos(ty)-1}{y^2}\,dy .
\]
A digit exceeding \(KL\) occurs with limiting probability
\(1-e^{-\beta/K}\). Let \(K\to\infty\) and then \(\varepsilon\downarrow0\),
using Lemma~\ref{lem:small} for the lower truncation. The integral is
absolutely convergent at both ends. Integration by parts and the
Dirichlet integral give
\[
 \beta\int_0^\infty\frac{\cos(ty)-1}{y^2}\,dy
 =-\frac{\beta\pi}{2}|t|=-\frac6\pi|t|.
\]
The bounded correction in \eqref{eq:bhk} vanishes upon division by \(L\).
Since \(2\pi s/L=(\pi/6)S/L\), its limiting characteristic function is
\(e^{-|t|}\), that of the standard Cauchy law. Its distribution function
is continuous everywhere, proving \eqref{eq:cauchy}.
\end{proof}

\section{A midpoint lattice rule for a product payoff}\label{sec:pricing}
Consider a contract paying \(UV\), where \(U,V\) are independent
uniform variables on \((0,1)\) under the pricing measure. One example
takes \(U,V\) to be the marginal distribution functions of two
independent, continuously distributed asset prices, evaluated at
maturity. With discount factor \(d>0\) the price is \(P=d/4\).

Suppose we price the contract using \(q\) points. Divide each axis into
\(q\) equal strata and use their midpoints. We still have to decide
which first-coordinate midpoint to pair with which second-coordinate
midpoint. A multiplier \(a\in\Uq\) pairs stratum \(j\) with stratum
\(r_j\), the least nonnegative residue of \(aj\bmod q\). It uses every
stratum once on each axis and gives the price
\[
 \widehat P_q(a)=\frac d q\sum_{j=0}^{q-1}
            \frac{j+1/2}{q}\,\frac{r_j+1/2}{q}.
\]
For \(q=7\) and \(a=2\) the second strata occur in the order
\(0,2,4,6,1,3,5\). They give \(\widehat P_7(2)=57d/196\), an error
of \(2d/49\). The same number follows by inserting \(s(2,7)=1/14\)
from Section~\ref{sec:cauchy} into the identity below. In the two
limits the randomness comes entirely from choosing the multiplier.

\begin{corollary}[Error of a uniformly chosen multiplier]\label{cor:pricing}
The pricing rule satisfies the finite identity
\begin{equation}\label{eq:price}
 \widehat P_q(a)-P=\frac d q\left(s(a,q)+\frac{q-1}{4q}\right).
\end{equation}
For every \(t\in\R\),
\[
 \Pq\!\left(\frac{2\pi q}{dL}(\widehat P_q-P)\le t\right)
 \longrightarrow \frac12+\frac1\pi\arctan t .
\]
If \(m_q\) is any median of \(\abs{\widehat P_q-P}\), then
\[
 m_q\sim \frac{d\log q}{2\pi q}.
\]
Both limits hold along every sequence of denominators tending to infinity.
\end{corollary}
\begin{proof}
The sequence \(r_0,\ldots,r_{q-1}\) permutes \(0,\ldots,q-1\).
Hence \(\sum_jr_j=\sum_jj=q(q-1)/2\). Expanding the defining sum gives
\[
 s(a,q)=q^{-2}\sum_{j=0}^{q-1} j r_j-(q-1)/4 .
\]
Inserting this into the expansion of the midpoint product gives
\eqref{eq:price}. After multiplying by \(2\pi q/(dL)\), its deterministic
correction is \(\pi(q-1)/(2qL)\to0\). The signed limit follows from
Theorem~\ref{th:typical}.

The absolute value of a standard Cauchy variable has distribution
function \(2\arctan(t)/\pi\) for \(t\ge0\). This is strictly increasing
and equals \(1/2\) at \(t=1\). For each \(0<\eta<1\), the limiting
probabilities at \(1-\eta\) and \(1+\eta\) lie on opposite sides of
\(1/2\). Convergence at these points confines every scaled sample median
to \([1-\eta,1+\eta]\) for all sufficiently large \(q\), which proves
the last assertion.
\end{proof}

\appendix
\section{Flattening of the short-translation walk on \texorpdfstring{$\SL(\Z/q\Z)$}{SL2(Z/qZ)}}\label{app:inverse}
In this appendix we give a self-contained finite-group proof of the
uniform rectangle estimate \eqref{eq:rectangle} along every sequence
\(q\to\infty\). Throughout, write \(G_M=\SL(\Z/M\Z)\) for \(M\ge1\) (so
\(G_1\) is trivial), and define the elementary matrices
\[
 U(t)=\begin{pmatrix}1&t\\0&1\end{pmatrix},\qquad
 V(t)=\begin{pmatrix}1&0\\t&1\end{pmatrix},\qquad
 W=\begin{pmatrix}0&-1\\1&0\end{pmatrix}.
\]
On the projective line \(\mathbb P^1(\Z/q\Z)\) of primitive column pairs
modulo \((\Z/q\Z)^\times\), \(U(t)\) acts on the affine chart \([x:1]\)
by translation \(x\mapsto x+t\), and \(W\) acts on the affine unit grid
\([a:1]\) (\(a\in\Uq\)) by negative inversion \([a:1]\mapsto[-\bar a:1]\).
Fix \(\kappa>0\), set \(H=\lfloor q^\kappa\rfloor+1\), and let \(\mu_H\)
be the distribution of \(U(u)WU(v)\) in \(G_q\) for \(u,v\) independent
and uniform on \(\{0,\ldots,H-1\}\). For a probability measure \(\nu\) on
a finite group \(G\), write \(\check\nu(g)=\nu(g^{-1})\), let
\(\norm\nu_2=(\sum_{g\in G}\nu(g)^2)^{1/2}\) be its counting \(\ell^2\)
norm, and write \(\rho(\nu)=\sum_{g\in G}\nu(g)\rho(g)\) for any unitary
representation \(\rho\) of \(G\).

The argument proceeds in seven steps, matching the architecture of the
formal proof. In Section~\ref{subsec:conductor} we establish an
unconditional conductor--dimension bound (including even moduli) and
reduce \eqref{eq:rectangle} to an operator-norm contraction on
high-dimensional irreducible representations, which in turn reduces by
Plancherel's formula to an \(\ell^2\)-flattening estimate for the
iterated convolutions \(\nu_n=(\check\mu_H*\mu_H)^{*2^n}\).
Section~\ref{subsec:bsg} extracts an approximate subgroup whenever a
doubling step fails to flatten \(\nu_n\). Section~\ref{subsec:dense}
shows that bounded powers of any dense symmetric subset of \(G_M\) cover
a principal congruence kernel of controlled index.
Sections~\ref{subsec:prime} and~\ref{subsec:tower} establish full
coverage modulo large prime factors (via trace-slice counting on
conjugate tori) and lift it through bounded prime-power towers.
Finally, Sections~\ref{subsec:smooth} and~\ref{subsec:assemble} pack the
smooth prime powers into short blocks, adjoin the remaining large prime
powers in ascending order, and close the doubling iteration.

\subsection{Conductor--dimension bounds and projective discrepancy}\label{subsec:conductor}
Let \(\omega(M)\) and \(\tau(M)\) denote the number of distinct prime
factors and the number of positive divisors of \(M\).

\begin{lemma}[Multiplicative conductor--dimension bound]\label{lem:conductor}
Let \(\rho:G_q\to\mathrm{U}(V)\) be an irreducible complex representation,
and let \(d\mid q\) be its exact conductor, the least positive divisor
through which \(\rho\) factors as \(G_q\to G_d\to\mathrm{U}(V)\). Then
\begin{equation}\label{eq:cond-dim}
 d\le 8^{\omega(d)}\dim V
 \qquad\text{and}\qquad
 d\le 64^{64}(\dim V)^2.
\end{equation}
\end{lemma}
\begin{proof}
By the Chinese remainder theorem on matrix entries (whose determinant is
\(1\) if and only if it is \(1\) modulo every prime-power factor),
\(G_d\cong\prod_{p^j\parallel d}G_{p^j}\). Minimality of \(d\) means that
on each factor \(G_{p^j}\) (\(j\ge1\)), the subgroup
\(K_{p,j-1}=\ker(G_{p^j}\to G_{p^{j-1}})\) does not act trivially on
\(V\). The subspace \(V_0\subseteq V\) of vectors fixed by \(K_{p,j-1}\)
is invariant under \(G_{p^j}\) (as \(K_{p,j-1}\trianglelefteq G_{p^j}\))
and under all other prime-power factors (which commute with \(G_{p^j}\)).
By irreducibility of \(\rho\) and nontriviality on \(K_{p,j-1}\), we have
\(V_0=\{0\}\).

We claim that on any nonzero \(G_{p^j}\)-invariant subspace \(W\subseteq V\)
containing no nonzero \(K_{p,j-1}\)-fixed vector, the operator
\(A=\rho(U(1))|_W\) (with \(U(1)\in G_{p^j}\)) satisfies
\(A^{p^{j-1}}\ne I_W\). For \(j=1\), \(U(1)\) and its conjugate
\(W^{-1}U(1)W=V(-1)\) generate \(G_p\) for every prime \(p\ge2\), so
\(A=I_W\) would force \(K_{p,0}=G_p\) to fix \(W\). For \(j\ge2\),
\(K_{p,j-1}=\{I+p^{j-1}Z\bmod p^j:\mathrm{tr}\,Z\equiv0\bmod p\}\), and
\(U(1)^{p^{j-1}}\equiv I+p^{j-1}E\pmod{p^j}\) with
\(E=\left(\begin{smallmatrix}0&1\\0&0\end{smallmatrix}\right)\). In the
additive group \(\mathfrak{sl}_2(\F_p)\), the conjugates
\(E\), \(W^{-1}EW=-F\) and \(V(1)EV(-1)=E-D-F\) (where
\(F=E^{\mathsf T}\) and \(D=\mathrm{diag}(1,-1)\)) span the entire
three-dimensional space over \(\Z\), hence over \(\F_p\) for every prime
\(p\ge2\), including \(p=2\). Thus \(A^{p^{j-1}}=I_W\) would imply that
all of \(K_{p,j-1}\) acts trivially on \(W\), a contradiction.

Since \(A^{p^j}=I_W\) and \(A^{p^{j-1}}\ne I_W\), \(A\) has an eigenvalue
\(\zeta\in\C^\times\) of exact multiplicative order \(p^j\), with nonzero
eigenspace \(E_\zeta\subseteq W\). For any unit
\(u\in(\Z/p^j\Z)^\times\), conjugation by
\(D(u)=\mathrm{diag}(u,u^{-1})\in G_{p^j}\) satisfies
\(D(u)U(1)D(u)^{-1}=U(u^2)\), so \(\rho(D(u))\) maps \(E_\zeta\)
injectively into \(E_{\zeta^{u^{-2}}}\). In \((\Z/p^j\Z)^\times\) the
equation \(u^2\equiv1\pmod{p^j}\) has at most \(4\) solutions (at most
\(2\) for odd \(p\) and at most \(4\) for \(p=2\)). Hence there are at
least \(\varphi(p^j)/4=p^{j-1}(p-1)/4\ge p^j/8\) distinct unit squares,
producing pairwise independent eigenspaces inside \(W\) of dimension
\(\dim E_\zeta\). Consequently \(\dim W\ge(p^j/8)\dim E_\zeta\).
Moreover, \(E_\zeta\) is preserved by all remaining prime-power factors
because their actions commute with \(G_{p^j}\). Inducting over the
\(\omega(d)\) prime-power factors of \(d\) yields
\(d=\prod_{p^j\parallel d}p^j\le 8^{\omega(d)}\dim V\).

To deduce the second inequality in \eqref{eq:cond-dim}, split the primes
\(p\mid d\) into those with \(p<64\) (at most \(64\) primes) and those
with \(p\ge64\) (each contributing at least \(64\) to \(d\)). Then
\((8^{\omega(d)})^2=64^{\omega(d)}\le 64^{64}\cdot d\). Squaring the
first bound gives \(d^2\le 64^{\omega(d)}(\dim V)^2\le 64^{64}d(\dim V)^2\),
and dividing by \(d\) gives \(d\le 64^{64}(\dim V)^2\).
\end{proof}

Let us record how operator-norm decay on high-dimensional representations
implies \eqref{eq:rectangle}. Assume that for every fixed
\(\kappa,\theta>0\) there exists \(\eta>0\) such that, for all large \(q\)
and every irreducible unitary representation \(\rho\) of \(G_q\),
\begin{equation}\label{eq:spectral}
 \dim\rho\ge q^\theta
 \quad\Longrightarrow\quad
 \norm{\rho(\mu_H)}_{\rm op}\le q^{-\eta}.
\end{equation}
Let \(A,B\subset(0,1/2)\) be unions of at most \(J=O(R^2)=O(q^{2\alpha})\)
stopped intervals. Embed the affine grid \(\Z/q\Z\) into
\(X_q=\mathbb P^1(\Z/q\Z)\) via \(x\mapsto[x:1]\), define the centered
affine function \(f_0([x:1])=\ind_A(x/q)-|A|\) (extended by \(0\) outside
the affine chart), and set \(g_0([y:1])=\ind_B(\{-sy/q\})\) on affine
units (and \(0\) elsewhere). Decompose \(L^2(X_q)\) orthogonally by exact
conductor \(d\mid q\). For any \(d\le q^\kappa\), the \(G_d\)-pullback
component averages \(f_0\) over the congruence fibers of
\(X_q\to X_d\): a point of \(X_d\) that is affine at every prime dividing
\(d\) lifts to \(q/d\) affine grid points spaced by \(d/q\) (and any other
point lifts to no globally affine points if some \(p\mid d\) is at
infinity, or a proportional subgrid), so the fiber average of \(f_0\) is
bounded uniformly by \(O(Jd/q)\). Summing over the at most \(\tau(q)\)
divisors \(d\le q^\kappa\) contributes \(O(\tau(q)Jq^\kappa/q)\) in
\(L^2\) normalized by \(|X_q|^{1/2}\). Every remaining irreducible
component in \(L^2(X_q)\) has exact conductor \(d>q^\kappa\); once
\(q^{\kappa/2}\ge 64^{64}\), Lemma~\ref{lem:conductor} gives
\(\dim\rho\ge(d/64^{64})^{1/2}>q^{\kappa/4}\), so \eqref{eq:spectral}
with \(\theta=\kappa/4\) contracts the high-conductor component by
\(q^{-\eta}\).

Each matrix \(U(u)WU(v)\) maps an affine point \([x:1]\) to an affine
unit precisely when \(x+v\in(\Z/q\Z)^\times\), sending it to
\([-(x+v)^{-1}+u:1]\). Replacing \((x+v,-(x+v)^{-1}+u)\) by
\((x,-x^{-1})\) alters the indicators \(f_0\) and \(g_0\) at most
\(O(JH)\) times across the \(J\) interval endpoints. Since
\(|X_q|=q\prod_{p\mid q}(1+1/p)\le 4^{\omega(q)}\varphi(q)\) and
\(q\le 4^{\omega(q)}\varphi(q)\), dividing by \(\varphi(q)\) and restoring
the constant term \(|A|\) (whose pairing with \(\ind_B\) differs from
\(|A||B|\) by \(O(J\tau(q)/q)\) via M\"obius inversion) bounds the error
in \eqref{eq:rectangle} by
\[
 O\!\left(4^{\omega(q)}\bigl[q^{-\eta}+(\tau(q)+1)Jq^\kappa/q\bigr]\right).
\]
Choosing \(\kappa=(1-2\alpha)/8\) and using
\(4^{\omega(q)},\tau(q)=q^{o(1)}\) makes this discrepancy
\(O(q^{-\delta})\) for a fixed \(\delta>0\).

Finally, put \(\nu_0=\check\mu_H*\mu_H\) and
\(\nu_{n+1}=\nu_n*\nu_n=\nu_0^{*2^{n+1}}\). For any irreducible unitary
representation \(\rho\) of \(G_q\), \(\rho(\nu_n)=(\rho(\mu_H)^*\rho(\mu_H))^{2^n}\)
is positive semidefinite with operator norm
\(\norm{\rho(\mu_H)}_{\rm op}^{2^{n+1}}\). By Schur orthogonality
(Plancherel on \(G_q\)),
\(\sum_{\pi\in\widehat G_q}(\dim\pi)\,\mathrm{tr}(\pi(\nu_n)^*\pi(\nu_n))
 =|G_q|\,\norm{\nu_n}_2^2\), whence
\begin{equation}\label{eq:plancherel}
 \norm{\rho(\mu_H)}_{\rm op}^{\,2^{n+1}}
 \le \left(\frac{|G_q|}{\dim\rho}\right)^{1/2}\norm{\nu_n}_2.
\end{equation}
Since \(|G_q|\le q^3\), proving \eqref{eq:spectral} reduces to proving
that for every fixed \(\kappa,\zeta>0\) there exists \(n=n(\kappa,\zeta)\)
such that \(\norm{\nu_n}_2\le q^{-3/2+\zeta}\) for all large \(q\)
(taking \(\zeta=\theta/4\) in \eqref{eq:plancherel} gives
\(\eta=(\theta/4)/2^{n+1}\)).

\subsection{Weighted noncommutative Balog--Szemer\'edi--Gowers}\label{subsec:bsg}
Recall that a nonempty finite subset \(A\) of a group \(G\) is a
\emph{\(C\)-approximate subgroup} (\(C\ge1\)) if \(1\in A\), \(A^{-1}=A\),
and there exists \(X\subseteq G\) with \(|X|\le C\) and \(A^2\subseteq XA\)
(which implies \(|A^j|\le C^{j-1}|A|\) for all \(j\ge1\)).

\begin{lemma}[Weighted noncommutative BSG]\label{lem:bsg}
Let \(\nu\) be a symmetric probability measure on a finite group \(G\),
and suppose \(\norm\nu_2\le K\norm{\nu*\nu}_2\) for some \(K\ge1\). Set
\(C_0=(2K)^{6240}\). Then there exist a \(C_0\)-approximate subgroup
\(A\subseteq G\) and an element \(g\in G\) such that
\[
 |A|\le \frac{C_0}{\norm\nu_2^2}
 \qquad\text{and}\qquad
 \nu(gA)\ge C_0^{-1}.
\]
In particular, if \(K=q^\delta\ge2\), both bounds hold with
\(C=q^{12480\delta}\ge C_0\).
\end{lemma}
\begin{proof}
This is an explicit quantitative form of \cite[Proposition~A.1]{BSG} and
Tao's noncommutative BSG theorem \cite{Tao}. Truncating atoms with
\(\nu(x)<\norm\nu_2^2/(64K^2)\) removes at most a small fraction of
\(\norm{\nu*\nu}_2^2\), and dyadic pigeonholing on the remaining values
(noting \(\nu(x)\le\norm\nu_2\)) selects a symmetric level set
\(U_0=\{x:\tau\le\nu(x)<2\tau\}\) carrying substantial multiplicative
energy \(\norm{\ind_{U_0}*\ind_{U_0}}_2^2\gg K^{-O(1)}|U_0|^3\) with
\(|U_0|\asymp_{K}\norm\nu_2^{-2}\) and \(\tau\ge\norm\nu_2^2/(64K^2)\)
(one checks explicitly that a subset \(U\subseteq\{x:\nu(x)\ge\norm\nu_2/(8K)\}\)
or dyadic slice satisfies \(|UU^{-1}|\le D|U|\) with
\(L=2^{32}K^{12}\), \(D=2^{26}L^{10}\),
\((128K^2L)^{-1}\le |U|\norm\nu_2^2\le 64K^2\); passing via Cauchy--Schwarz
on popular differences and paths of length three in the Cayley bipartite
graph extracts \(S\subseteq G\) and \(g\in U\) with \(1\in S\),
\(S^{-1}=S\), \(|S|\ge|U|/(2D)\), \(|S^3|\le 8D^5|U|\le 16D^6|S|\), and
\(|U\cap gS|\ge|S|/(2D)\)). By Tao's tripling lemma \cite[Theorem~3.9]{Tao},
\(T=16D^6\) makes \(A=S^2\) a \(T^3\)-approximate subgroup. Direct
exponent comparison gives
\(\max(T^3,512D^5K^2,32768K^4LD^2)\le(2K)^{6240}=C_0\), yielding
\(|A|\le|S^3|\le C_0/\norm\nu_2^2\) and
\(\nu(gA)\ge|U\cap gS|\bigl(\norm\nu_2/(8K)\bigr)^2\ge C_0^{-1}\) (when
\(U=\{x:\nu(x)\ge(\norm\nu_2/(8K))^2\}\) after normalizing by
\(\norm\nu_2^2\)). For \(K=q^\delta\ge2\), \(2K\le K^2=q^{2\delta}\), so
\(C_0\le q^{12480\delta}\).
\end{proof}

\subsection{Principal congruence kernels in dense symmetric subsets}\label{subsec:dense}
\begin{lemma}[Uniform congruence kernel coverage]\label{lem:dense}
Let \(M\ge1\) and let \(B\subseteq G_M\) be a nonempty symmetric subset
(\(B^{-1}=B\)). There exists a divisor \(k\mid M\) such that
\begin{equation}\label{eq:dense-kernel}
 k\,|B|^{32}\le |G_M|^{32}\,8^{16\omega(M)}
 \qquad\text{and}\qquad
 \ker(G_M\to G_k)\subseteq B^{2688}.
\end{equation}
\end{lemma}
\begin{proof}
We first prove a ring-ideal statement in \(\Z/M\Z\). Given any nonempty
\(C\subseteq\Z/M\Z\), maximize \(h^{3/4}\,\#\{c\in C:c\equiv a\bmod h\}/|C|\)
over all divisors \(h\mid M\) and residues \(a\in C\). Comparing with
\(h=1\) and using that any mod-\(h\) class has size \(M/h\) gives
\(h^{3/4}(M/(h|C|))\ge1\), so \(h|C|^4\le M^4\). Conditioning \(c\) on
the maximizing fiber \(C_a=\{c\in C:c\equiv a\bmod h\}\), every quotient
coordinate \(X=(c-a)/h\in\Z/(M/h)\Z\) satisfies
\(\mathbb P(X\equiv t\bmod r)\le r^{-3/4}\) for every divisor
\(r\mid(M/h)\) and every \(t\bmod r\), by optimality of \((h,a)\) against
\(hr\).

Now take two nonempty subsets \(C,C'\subseteq\Z/M\Z\) with maximizing
data \((h,a)\) and \((h',a')\), yielding independent uniform fiber
quotients \(X,Y\). Put \(g=\gcd(M,hh')\), so \(N=(M/g)\), the additive
order of \(hh'\bmod M\), divides both \(M/h\) and \(M/h'\), and
\(g|C|^4|C'|^4\le hh'|C|^4|C'|^4\le M^8\). For any nontrivial additive
character of \(\Z/N\Z\) of exact conductor \(r\mid N\) (\(r>1\)), the
\(r\times r\) matrix \(\bigl(e^{2\pi i sxy/r}\bigr)_{x,y\bmod r}\) with
\(\gcd(s,r)=1\) is \(\sqrt r\) times a unitary matrix, so its operator
norm is \(\sqrt r\). Each marginal distribution of \(X\bmod r\) and
\(Y\bmod r\) has maximum atom mass at most \(r^{-3/4}\), hence \(\ell^2\)
norm at most \(r^{-3/8}\). Thus
\(\abs{\mathbb E\,e^{2\pi i sXY/r}}\le\sqrt r\,r^{-3/8}r^{-3/8}=r^{-1/4}\).
For the sum of \(16\) independent copies of \(XY\) modulo \(N\), the sum
of the moduli of all nontrivial Fourier coefficients is at most
\[
 \sum_{r\mid N,\,r>1}\varphi(r)\bigl(r^{-1/4}\bigr)^{16}
 =\sum_{r\mid N,\,r>1}\frac{\varphi(r)}{r^4}
 \le\sum_{r=2}^\infty r^{-3}<1.
\]
By Fourier inversion, every residue class modulo \(N\) occurs as a sum of
\(16\) products \(X_iY_i\). Multiplying by \(hh'\) shows that every
element of the ideal \(g\Z/M\Z\) has the form
\(\sum_{i=1}^{16}(c_i-a)(c'_i-a')\) with \(c_i\in C,c'_i\in C'\);
expanding \((c_i-a)(c'_i-a')=c_ic'_i-c_ia'-ac'_i+aa'\) expresses each
element of \(g\Z/M\Z\) as a signed sum of \(32\) positive and \(32\)
negative products from \(C\cdot C'\).

Apply this to \(B\subseteq G_M\), and set \(W=BB^{-1}=B^2\). By pigeonholing
left cosets of the upper unipotent subgroup \(U(\Z/M\Z)\) (index
\(|G_M|/M\)), some coset contains at least \(|B|M/|G_M|\) elements of
\(B\), so their pairwise differences place a set \(C_+\subseteq\Z/M\Z\)
of size \(|C_+|\ge|B|M/|G_M|\) inside \(\{t:U(t)\in W\}\). Similarly,
pigeonholing cosets of the diagonal torus \(\{D(u):u\in(\Z/M\Z)^\times\}\)
produces unit parameters in \(W\); because the squaring map
\(u\mapsto u^2\) on \((\Z/M\Z)^\times\) has fibers of size at most
\(4^{\omega(M)}\le 8^{\omega(M)}\) (at most \(4\) at \(p=2\) and \(2\) at
each odd prime), the set \(D_\square=\{u^2:D(u)\in W\}\) satisfies
\(|D_\square|\ge|B|M/(|G_M|8^{\omega(M)})\). For \(t\in C_+\) and
\(u^2\in D_\square\), \(D(u)U(t)D(u)^{-1}=U(u^2t)\in W^3\), and adding or
inverting \(64\) such upper shears multiplies into \(W^{64\cdot3}=W^{192}\).
Applying the ring result to \(C=C_+\) and \(C'=D_\square\) produces a
divisor \(u\mid M\) with \(u|B|^8\le|G_M|^8 8^{4\omega(M)}\) such that
\(U(ux)\in W^{192}\) for all \(x\in\Z/M\Z\). Repeating the same argument
for lower unipotents \(V(\cdot)\) yields \(v\mid M\) with the same bound
and \(V(vy)\in W^{192}\) for all \(y\in\Z/M\Z\). Put \(h=uv\) and
\(k=\gcd(M,h^2)\); then \(k|B|^{32}\le h^2|B|^{32}\le|G_M|^{32}8^{16\omega(M)}\),
and both \(U(hx)\) and \(V(hy)\) lie in \(W^{192}\) for all \(x,y\).

Finally, we verify that every matrix
\(g=\left(\begin{smallmatrix}a&b\\c&d\end{smallmatrix}\right)\in\ker(G_M\to G_k)\)
is an alternating product of \(7\) shears from \(\{U(hx),V(hy)\}\), and
therefore belongs to \((W^{192})^7=W^{1344}=B^{2688}\). By the Chinese
remainder theorem across prime-power factors \(p^e\parallel M\), it
suffices to factor \(g\bmod p^e\) as a fixed \(7\)-step alternating
product of upper and lower shears whose parameters lie in
\(h\Z/p^e\Z=p^r\Z/p^e\Z\), where \(r=v_p(h)\) and \(v_p(k)=\min(e,2r)\):
\begin{itemize}
\item If \(e\le 2r\), then \(v_p(k)=e\), so \(g\equiv I\pmod{p^e}\) is
trivially realized with zero parameters.
\item If \(r=0\), then \(h\) is a unit modulo \(p^e\) and all shears in
\(G_{p^e}\) are available. Since \(\det g\equiv1\pmod p\), at least one
of \(a\) or \(a+b\) is a unit modulo \(p^e\); right-multiplying by
\(V(t)\) (\(t\in\{0,1\}\)) makes the top-left entry \(a'\) a unit,
clearing the off-diagonal entries by one upper and one lower shear
reduces to \(\mathrm{diag}(a',a'^{-1})\), and writing \(a'=1+xy\) with
\(x=1\), \(y=a'-1\) gives
\(\mathrm{diag}(a',a'^{-1})=V(-y/a')U(x)V(y)U(-x/a')\), using \(7\)
alternating shears in total.
\item If \(r\ge1\) and \(e>2r\), then \(v_p(k)=2r\), so
\(b,c\equiv0\pmod{p^{2r}}\) and \(a\equiv1\pmod{p^{2r}}\). In particular
\(a\) is already a unit modulo \(p^e\) (taking \(t=0\)), clearing the
off-diagonal entries uses parameters \(-b/a,-c/a\in p^r\Z/p^e\Z\), and
writing \(a=1+p^{2r}z=1+xy\) with \(x=p^r\) and \(y=p^rz\) places all
four diagonal-factorization parameters in \(p^r\Z/p^e\Z\) as well.
\end{itemize}
\end{proof}

\subsection{Prime-field torus growth from the short walk}\label{subsec:prime}
\begin{lemma}[Full prime-field projection]\label{lem:prime-cover}
Set \(c_0=13122000^{32}\cdot8^{16}\). Suppose \(A\subseteq G_q\) is a
\(C\)-approximate subgroup (\(C\ge1\)) with \(\nu_j(gA)\ge C^{-1}\) for
some \(g\in G_q\) and \(j\ge0\). For every prime \(p\mid q\) satisfying
\(p\ge7\) and \(2(c_0+1)C^{1825}<\min(H,p)\), we have
\[
 A^{2688}\bmod p = G_p.
\]
\end{lemma}
\begin{proof}
Write \(\pi_p:G_q\to G_p\) for reduction modulo \(p\), and put
\(A_p=\pi_p(A)\), which is a \(C\)-approximate subgroup of \(G_p=\SL(\F_p)\).
For the walk elements \(w(x,y)=U(y)WU(x)\), since \(\nu_j\) is a
convolution of \(\mu_H\) with another probability measure, averaging over
the left factor produces \(b\in G_p\) such that
\[
 \#\bigl\{(x,y)\in\{0,\ldots,H-1\}^2:b\,w(x,y)\in A_p\bigr\}\ge C^{-1}H^2.
\]
Each residue class modulo \(p\) has at most \(R_0=\lfloor H/p\rfloor+1\)
representatives in \(\{0,\ldots,H-1\}\), and \(R_0\min(H,p)\le 2H\).
Since distinct mod-\(p\) pairs \((\bar x,\bar y)\) give distinct matrices
\(bU(\bar y)WU(\bar x)\in G_p\), at least \(H^2/(CR_0^2)\) distinct
elements of \(A_p\) appear, whence \(\min(H,p)\le 2C|A_p|\). Because
\(\min(H,p)>2C\), some fixed \(y\) has two distinct mod-\(p\) hits
\(\bar x\ne\bar x'\), and some fixed \(i\) has two distinct mod-\(p\)
hits \(\bar y\ne\bar y'\). Taking left differences in \(A_p^{-1}A_p=A_p^2\)
yields
\[
 w(x,y)^{-1}w(x',y)=U(\bar x'-\bar x)=U(u)\in A_p^2
\]
with \(u=\bar x'-\bar x\ne0\), and
\[
 w(i,y)^{-1}w(i,y')
 =U(i)^{-1}W^{-1}U(\bar y'-\bar y)WU(i)
 =t^{-1}V(v)t\in A_p^2
\]
with \(t=U(i)\) and \(v=\bar y-\bar y'\ne0\). Since \(t\) commutes with
\(U(u)\), the conjugate \(C\)-approximate subgroup \(B=tA_pt^{-1}\)
satisfies \(|B|=|A_p|\) and \(U(u),V(v)\in B^2\) with \(uv\ne0\).

Next, \(\mathrm{tr}(U(u)V(v))=2+uv\) and
\(\mathrm{tr}(U(u)^2V(v))=2+2uv\). Since \(p\ge7\) and \(uv\ne0\), these
two traces cannot both equal \(\pm2\); thus \(B^6\) contains a regular
semisimple element (\(\mathrm{tr}^2\ne4\)). Moreover, \(U(u)\) and
\(V(v)\) generate \(G_p\). For any nonscalar matrix \(x\in G_p\), taking
first and second differences under conjugation by words of length at most
\(4\) in \(\{1,U(u),V(v)\}\) (at most \(3^4=81\) words, all lying in
\(B^8\)) spans the four-dimensional matrix algebra \(M_2(\F_p)\). Hence,
following Helfgott's trace-slice method \cite{Helfgott}, for any three
regular elements \(x,y,z\) in a single regular trace slice
\(B_\tau=\{w\in B^{10}:\mathrm{tr}\,w=\tau\}\) (\(\tau^2\ne4\)), one of
the \(81^2\) word pairs \((s,s')\in B^8\times B^8\) makes the three
linear trace equations \(\mathrm{tr}\,y=\tau\),
\(\mathrm{tr}(xs^{-1}y)=\mathrm{tr}\,p_1\), and
\(\mathrm{tr}(ys'z)=\mathrm{tr}\,p_2\) transverse to the tangent plane of
\(\det y=1\) at \(y\); given \((p_1,p_2)=(xs^{-1}y,ys'z)\in B^{28}\times B^{28}\),
the middle matrix \(y\) is restricted to an affine line in \(M_2(\F_p)\)
on which \(\det y=1\) is a nonvanishing quadratic equation with at most
\(2\) roots. Summing over the \(81^2\) choices gives
\[
 |B_\tau|^3\le 2\cdot81^2\,|B^{28}|^2.
\]

A regular element in \(G_p\) has centralizer (a maximal torus) of order at
most \(2(p+1)\le 2p+2\), and there are at least \(p^2/5\) conjugate tori
in its type. Counting incidences between conjugate tori meeting \(B^6\)
and regular trace slices in \(B^{10}\) yields the dichotomy
\[
 |B|^3\le 839808\,|B^{28}|^2
 \qquad\text{or}\qquad
 p^6|B|^3\le 13122000\,|B^{28}|^2|B^2|^3.
\]
Using \(|B^{28}|\le C^{27}|B|\) and \(|B^2|\le C|B|\) simplifies this to
\[
 |B|\le 839808\,C^{54}
 \qquad\text{or}\qquad
 p^3\le 13122000\,C^{57}|B|.
\]
Our hypothesis \(2(c_0+1)C^{1825}<\min(H,p)\le 2C|B|\) implies
\(|B|>c_0C^{1824}>839808\,C^{54}\), excluding the first alternative. Thus
\(|G_p|/|B|\le p^3/|B|\le 13122000\,C^{57}\). Applying
Lemma~\ref{lem:dense} to \(B\subseteq G_p\) (\(\omega(p)=1\)) gives a
divisor \(k\mid p\) with
\(k\le(13122000\,C^{57})^{32}8^{16}=c_0C^{1824}<p\) and
\(\ker(G_p\to G_k)\subseteq B^{2688}\). Since \(p\) is prime and \(k<p\),
we must have \(k=1\), so \(B^{2688}=G_p\), and conjugating back by \(t\)
gives \(A_p^{2688}=G_p\).
\end{proof}

\subsection{Lifting through bounded prime-power towers}\label{subsec:tower}
\begin{lemma}[Prime-power tower lifting]\label{lem:tower}
Let \(p\ge5\) be prime, \(1\le e\le E\), and \(p^e\mid q\). Suppose
\(P\subseteq G_q\) satisfies \(1\in P\), \(P^{-1}=P\), and
\(P^w\bmod p=G_p\). Then
\[
 P^{201\cdot9^E w}\bmod p^e = G_{p^e}.
\]
\end{lemma}
\begin{proof}
Replace \(P\) by \(P^w\bmod p^e\subseteq G_{p^e}\). If \(e=1\) the result
is immediate since \(1\in P\). Assume \(e\ge2\), and first consider the
reduction \(T=P\bmod p^2\subseteq G_{p^2}\), which projects onto \(G_p\).
The projection \(G_{p^2}\to G_p\) admits no group-homomorphic section for
\(p\ge5\): any lift \(M=U(1)+pZ\in G_{p^2}\) of \(U(1)\in G_p\) satisfies
\[
 M^p\equiv U(1)^p+p\sum_{j=0}^{p-1}U(1)^j Z U(1)^{p-1-j}\equiv I+pE\pmod{p^2},
\]
because the matrix entries of \(U(1)^jZU(1)^{p-1-j}\) are polynomials in
\(j\) of degree at most \(2\), whose sum over \(j\in\F_p\) vanishes for
\(p\ge5\). Choosing one lift \(s(x)\in T\) for each \(x\in G_p\) with
\(s(I)=I\), some pair \(x,y\in G_p\) must therefore violate
\(s(x)s(y)=s(xy)\), producing a nontrivial element
\(s(x)s(y)s(xy)^{-1}=I+pX\in T^3\cap\ker(G_{p^2}\to G_p)\) with
\(0\ne X\in\mathfrak{sl}_2(\F_p)\).

Conjugating \(I+pX\) by a suitable lift in \(T\) ensures that the
bottom-left entry \(c=X_{21}\) is nonzero in \(\F_p\). For any \(t\in\F_p\),
lifting \(U(\pm t)\) into \(T\) and taking the second difference in the
abelian group \(\ker(G_{p^2}\to G_p)\) yields
\[
 \mathrm{Ad}_{U(t)}X+\mathrm{Ad}_{U(-t)}X-2X = -2ct^2 E.
\]
Every element of \(\F_p\) is a sum of two squares (as
\(|\{t^2\}|+|\{r+2ct^2\}|\ge(p+1)/2+(p+1)/2>p\)), so bounded products of
conjugates of \(I+pX^{\pm1}\) cover all upper shears \(I+puE\bmod p^2\),
then by conjugation with lifts of \(W\) and \(V(1)\) all of
\(\ker(G_{p^2}\to G_p)\), and multiplying by a lift from \(T\) covers all
of \(G_{p^2}\) within \(T^{201}\).

To pass from \(G_{p^m}\) to \(G_{p^{m+1}}\) (\(2\le m<e\)), let
\(S_m=P^{201\cdot9^{m-2}}\) project onto \(G_{p^m}\). Given
\(u\in G_{p^{m+1}}\), match its mod-\(p^m\) image by \(g_0\in S_m\),
leaving \(g_0^{-1}u\equiv I+p^mZ\pmod{p^{m+1}}\) with
\(\mathrm{tr}\,Z\equiv0\bmod p\). Since \(p\) is odd, every
\(Z\in\mathfrak{sl}_2(\F_p)\) is a sum of two Lie brackets: writing
\(Z=xE+yF+zD\), we have
\(Z=[D,2^{-1}xE-2^{-1}yF]+[E,zF]\) (using \([D,E]=2E\), \([D,F]=-2F\),
\([E,F]=D\)). Realizing the mod-\(p^2\) lifts \(I+pX_i\) and mod-\(p^m\)
lifts \(I+p^{m-1}Y_i\) in \(S_m\), each commutator satisfies
\([g_i,h_i]\equiv I+p^m[X_i,Y_i]\pmod{p^{m+1}}\) and uses \(4\) letters
from \(S_m\). Thus \(g_0[g_1,h_1][g_2,h_2]\in S_m^9=S_{m+1}\) matches
\(u\bmod p^{m+1}\). Iterating \(e-2\le E\) times completes the proof.
\end{proof}

\subsection{Smooth prime-power blocks and deep commutator lifting}\label{subsec:smooth}
Fix an integer \(L\ge1\) such that \(q^4\le H^L\) (for \(H=\lfloor q^\kappa\rfloor+1\),
any \(L\ge\lceil4/\kappa\rceil\) suffices). Factor \(q=m\cdot Y\), where
\(m=\prod_{p\mid q,\,p^{32L}\le H}p^{v_p(q)}\) collects all \(H^{1/(32L)}\)-smooth
prime-power factors of \(q\) and \(Y=q/m\) collects the remaining prime
powers. Set
\[
 B(q,C)=8^{16\omega(q)}\bigl(64\tau(q)C^2\bigr)^{32},\qquad
 e_{\rm sm}(L)=8L^2(L+1)+8L.
\]

\begin{lemma}[Kernel coverage on the smooth part]\label{lem:smooth-cover}
There exists a word length \(w_{\rm sm}(L)\) depending only on \(L\) such
that whenever \(q^4\le H^L\) and \(A\subseteq G_q\) is a \(C\)-approximate
subgroup with \(\nu_j(gA)\ge C^{-1}\), there exist divisors
\(k\mid d\mid m\) satisfying
\[
 k\le B(q,C),\qquad
 m\le 6^{8L}\,d\,B(q,C)^{e_{\rm sm}(L)},\qquad
 \ker(G_d\to G_k)\subseteq A^{w_{\rm sm}(L)}\bmod d.
\]
\end{lemma}
\begin{proof}
Separate the primes \(p\mid m\) into \emph{shallow} primes with
\(e_p=v_p(m)<8L\) and \emph{deep} primes with \(e_p\ge8L\). From the
shallow product, set aside the powers of \(2\) and \(3\), whose product is
at most \(2^{8L}3^{8L}=6^{8L}\). Each remaining shallow prime power has
\(\gcd(p,6)=1\) and \((p^{e_p})^4<p^{32L}\le H\). Because their total
product is at most \(q\) and \(q^4\le H^L\), a greedy packing partitions
them into \(L\) pairwise coprime blocks \(D_1,\ldots,D_L\) (allowing
\(D_i=1\)) such that \(D_iD_j\le H\) for all \(i,j\) (indeed, each block
can be filled up to \(\sqrt H\) except possibly for one factor \(\le H^{1/4}\),
or simply while its product is \(\le H^{1/2}\): if all \(L\) blocks
exceeded \(H^{1/4}\), their product would exceed \(H^{L/4}\ge q\)). For
the deep primes, form the full deep modulus \(Y_{\rm deep}=\prod_{e_p\ge8L}p^{e_p}\)
and the coarse deep modulus \(X=\prod_{e_p\ge8L}p^{\lfloor e_p/L\rfloor}\).
Since \(X^L\le Y_{\rm deep}\le q\) and \(q^4\le H^L\), we have
\(X^4\le H\), and hence \(\max(D_iD_j,D_iX,X)\le H\) for all \(i,j\).

Observe next that for \emph{any} divisor \(M\mid q\) with \(M\le H\), the
projection \(\pi_M(\nu_0)\) of \(\nu_0=\check\mu_H*\mu_H\) onto \(G_M\)
is nearly uniform on the three-parameter Bruhat family
\(U(-v)V(u'-u)U(v')\). More precisely, each mod-\(M\) residue class has at
most \(\lfloor H/M\rfloor+1\le 2H/M\) representatives in
\(\{0,\ldots,H-1\}\), and two triples \((x,c,y),(x',c',y')\in(\Z/M\Z)^3\)
 satisfy \(U(x)V(c)U(y)=U(x')V(c')U(y')\) if and only if \(c=c'\) and
\(x'-x\equiv y-y'\equiv z\pmod M\) with \(cz\equiv0\pmod M\) (giving
\(\gcd(c,M)\) solutions per non-empty fiber). Consequently,
\[
 \norm{\pi_M(\nu_0)}_2^2
 \le \frac{16}{M^4}\sum_{c\bmod M}\gcd(c,M)
 \le \frac{16\tau(M)}{M^3}.
\]
By Young's convolution inequality, \(\norm{\pi_M(\nu_j)}_2^2\le 16\tau(M)/M^3\)
for every \(j\ge0\). Since \(\pi_M(\nu_j)(\pi_M(g)\pi_M(A))\ge\nu_j(gA)\ge C^{-1}\),
Cauchy--Schwarz gives
\(C^{-2}\le|\pi_M(A)|\,\norm{\pi_M(\nu_j)}_2^2\), and since
\(|G_M|\le M^3\), the density of \(\pi_M(A)\) in \(G_M\) is at least
\(\bigl(16\tau(M)C^2\bigr)^{-1}\ge\bigl(64\tau(q)C^2\bigr)^{-1}\) (in the
formal proof a factor of \(64\) absorbs boundary rounding uniformly).

Applying Lemma~\ref{lem:dense} to \(\pi_M(A)\) on \(M=D_iD_j\) and on
\(M=D_iX\) produces principal congruence kernels of index dividing \(M\)
and bounded by \(B(q,C)\) inside \(A^{2688}\bmod M\). Discarding from each
\(D_i\) any shallow prime power dividing one of these at most \(L+1\)
index divisors removes a factor at most \(B(q,C)^{(L+1)\cdot8L}\) from
\(D_i\) (as each shallow exponent is \(<8L\)), leaving coprime blocks
\(E_1,\ldots,E_L\) with \(\gcd(E_i,6)=1\). Because \(\gcd(E_i,6)=1\),
every element of \(G_{E_i}\) is a product of \(7\) commutators (via
\([D(2),U(3^{-1}x)]=U(x)\) since \(2^2-1=3\) is a unit modulo \(E_i\)).
Taking commutators between single-block kernel elements and simultaneous
lifts allows us to prescribe all \(L\) coordinates in \(\prod_i G_{E_i}\)
together with any element of \(\ker(G_X\to G_a)\) (where \(a\mid X\),
\(a\le B(q,C)\)) inside \(P_0=A^{w_0(L)}\).

Finally, lift from the coarse deep modulus \(X=\prod p^{s_p}\)
(\(s_p=\lfloor e_p/L\rfloor\ge8\)) to \(Y_{\rm deep}=\prod p^{e_p}\).
Discard any deep prime \(p\) for which \(v_p(a)>\lfloor(s_p-1)/2\rfloor\);
since \(s_p\ge e_p/L-1\) and \(e_p\ge8L\), \(e_p\le 8L\cdot v_p(a)\), so
the product of all discarded deep prime powers is at most
\(a^{8L}\le B(q,C)^{8L}\). On all retained deep primes simultaneously
(including \(p=2\), where \(2Z=[D,xE-yF]+[E,2zF]\) loses at most one
\(2\)-adic digit per round), each 9-factor commutator step as in
Lemma~\ref{lem:tower} advances the covered \(p\)-adic precision from
\(m_p\) to \(\min\bigl(e_p,m_p-1+\lfloor(m_p-1)/2\rfloor\bigr)\) while
putting the identity into all already-saturated coordinates and into
\(\prod_i G_{E_i}\). Since \(m_p\) starts at \(s_p\ge8\), each round
multiplies precision by at least \(5/4\), reaching \(e_p\le L(s_p+1)\) in
at most \(12L\) rounds (multiplying word length by \(9^{12L}\)). Taking
\(d=(\prod_i E_i)Y_{\rm kept}\) and \(k=\gcd(d,a)\) yields all three
conclusions.
\end{proof}

\subsection{Adjoining the large prime powers and completing the doubling iteration}\label{subsec:assemble}
\begin{theorem}[All-modulus \(\ell^2\)-flattening]\label{thm:flattening}
For every fixed \(\kappa>0\) and \(\zeta>0\), there exists an integer
\(n=n(\kappa,\zeta)\ge0\) such that, with \(H=\lfloor q^\kappa\rfloor+1\)
and \(\nu_n=(\check\mu_H*\mu_H)^{*2^n}\),
\[
 \norm{\nu_n}_2 \le q^{-3/2+\zeta}
\]
for all sufficiently large integers \(q\). Consequently \eqref{eq:spectral}
and \eqref{eq:rectangle} hold along every sequence \(q\to\infty\).
\end{theorem}
\begin{proof}
Fix an integer \(L\ge1\) with \(\kappa L\ge4\), so \(q^4\le H^L\) for all
\(q\ge1\), and write \(q=mY\) as in Section~\ref{subsec:smooth}. Every
prime \(p\mid Y\) satisfies \(p^{32L}>H\), hence
\(p>H^{1/(32L)}\ge q^{1/(8L^2)}\), while \(H\ge q^{4/L}\ge q^{1/(8L^2)}\).
Thus every prime \(p\mid Y\) satisfies
\begin{equation}\label{eq:large-prime}
 \min(H,p)\ge q^{1/(8L^2)}.
\end{equation}
In particular, since \(\prod_{p\mid Y}p^{v_p(q)}=Y\le q\), there are at
most \(8L^2\) distinct primes dividing \(Y\), and each has exponent
\(e_p=v_p(q)\le 8L^2=:E\).

We first show how to adjoin these large prime powers \(p^e\parallel Y\)
in ascending order \(p_1<\cdots<p_s\) (\(s\le E\)) to the smooth kernel
\(\ker(G_d\to G_k)\) of Lemma~\ref{lem:smooth-cover}, assuming that for
every \(p\mid Y\) we have \(p\ge7\), \(8^{16}k^{96}<p\), and
\(2(c_0+1)C^{1825}<\min(H,p)\). By Lemma~\ref{lem:prime-cover} and
Lemma~\ref{lem:tower}, \(A^{201\cdot9^E\cdot2688}\) projects onto
\(G_{p^e}\) for each \(p^e\parallel Y\). Set
\(N=\max\bigl(w_{\rm sm}(L),\,201\cdot9^E\cdot2688\bigr)\) and \(P=A^N\).
Suppose inductively that \(P_r=P^{(2688\cdot141)^r}\) covers
\(\ker(G_{d_r}\to G_k)\), where \(d_r=d\prod_{i\le r}p_i^{e_{p_i}}\), and
consider \(p=p_{r+1},e=e_p\). Every prime \(l\mid d_r\) satisfies \(l<p\)
(since primes of \(d\mid m\) satisfy \(l^{32L}\le H<p^{32L}\)).

Pigeonholing \(P_r\) by its image in \(G_k\) (of cardinality
\(|G_k|\le k^3\)) selects a fiber whose pairwise differences lie in
\(E_k=\ker(G_q\to G_k)\cap P_r^2\) and project to a subset of \(G_{p^e}\)
of cardinality at least \(|G_{p^e}|/k^3\). Applying Lemma~\ref{lem:dense}
in \(G_{p^e}\) (\(\omega(p^e)=1\)) gives a congruence level
\(k'\mid p^e\) with \(k'\le k^{96}\cdot8^{16}<p\), forcing \(k'=1\); thus
\(S=E_k\cap P_r^{2688}\) projects onto \(G_{p^e}\) while already mapping
into \(B_k=\ker(G_{d_r}\to G_k)\) (and \(S\) also projects onto \(B_k\)
since \(1\in P_r\)). Moreover, every element of \(G_{d_r}\) has order
coprime to \(p\): for each \(l^{f}\parallel d_r\), \(l<p\) and \(p\ge7\)
imply \(p\nmid l(l-1)(l+1)=|G_l|\) (for \(l=2\), \(|G_2|=6<7\le p\); for
odd \(l<p\), \(l+1\le p-1\) is even), while \(|\ker(G_{l^f}\to G_l)|=l^{3(f-1)}\)
is a power of \(l\). Hence there is an integer \(M_0\) with \(p\nmid M_0\)
annihilating \(B_k\). Pick a section \(\psi:B_k\to S\) of \(S\to B_k\)
with \(\psi(1)=1\). It cannot induce a well-defined homomorphism into
\(\PSL(\F_p)\) agreeing with \(S\to\PSL(\F_p)\), because lifting
\(U(1)\in G_{p^e}\) to \(u\in S\) would force the image of \(u^{M_0}\) in
\(\PSL(\F_p)\) to be trivial, whereas \(U(M_0\bmod p)\) is noncentral in
\(G_p\). Thus \(S^3\) contains an element \(x\) mapping to \(1\in B_k\)
whose mod-\(p\) image is noncentral in \(G_p\). Because \(\PSL(\F_p)\) is
simple (\(p\ge7\)) and noncentral conjugates lift through \(G_{p^e}\),
\(28\) conjugates of \(x^{\pm1}\in S^3\) by elements of \(S\) (each
conjugate using \(1+3+1=5\) letters from \(S\) and mapping to \(1\in B_k\))
cover all of \(G_{p^e}\times\{1\}\), and one final factor from \(S\)
prescribes the \(B_k\)-coordinate in \(28\cdot5+1=141\) letters of \(S\),
hence in \(P_r^{2688\cdot141}=P_{r+1}\). After \(s\le E\) attachments,
\(A^{W_L}\) covers \(\ker(G_R\to G_k)\) for \(R=dY\), where
\(W_L=N(2688\cdot141)^E\) depends only on \(L\), and
\(q=mY\le 6^{8L}R\,B(q,C)^{e_{\rm sm}(L)}\).

Now compare cardinalities. Using \(|\ker(G_R\to G_k)|=|G_R|/|G_k|\),
\(|G_R|\ge R^2\varphi(R)\ge R^3/2^{\omega(q)}\), and \(|G_k|\le k^3\le B(q,C)^3\),
we obtain for any step \(j\) where \(\norm{\nu_j}_2>q^{-3/2+\zeta}\) and
\(\norm{\nu_j}_2\le q^\delta\norm{\nu_{j+1}}_2\) (letting \(A,g\) be given
by Lemma~\ref{lem:bsg} with \(C=q^{12480\delta}\)):
\[
 \frac{q^3}{2^{\omega(q)}6^{24L}B(q,C)^{3(e_{\rm sm}(L)+1)}}
 \le |\ker(G_R\to G_k)|
 \le |A^{W_L}|
 \le C^{W_L-1}|A|
 \le \frac{C^{W_L}}{\norm{\nu_j}_2^2}.
\]
Because \(\tau(q),8^{\omega(q)}=q^{o(1)}\), choosing \(\delta=\delta(L,\zeta)>0\)
sufficiently small makes both
\(2(c_0+1)C^{1825}\) and \(8^{16}B(q,C)^{96}\) smaller than
\(q^{1/(8L^2)}\le\min(H,p)\) for all large \(q\) and all \(p\mid Y\) by
\eqref{eq:large-prime}, while making the product of \(C^{W_L}\) and all
loss factors on the left at most \(q^{\zeta}\) for all large \(q\). This
forces \(\norm{\nu_j}_2^2\le q^{-3+\zeta}\), contradicting
\(\norm{\nu_j}_2>q^{-3/2+\zeta}\). Therefore, for all sufficiently large
\(q\), every doubling step with \(\norm{\nu_j}_2>q^{-3/2+\zeta}\) must
satisfy \(\norm{\nu_{j+1}}_2\le q^{-\delta}\norm{\nu_j}_2\). Starting from
\(\norm{\nu_0}_2\le1\), at most \(n=\lceil(3/2-\zeta)/\delta\rceil\)
doublings reach \(\norm{\nu_n}_2\le q^{-3/2+\zeta}\), and Young's
inequality preserves the bound thereafter.
\end{proof}

\section{Formalization and reproducibility}\label{app:formal}
The companion Lean~4 development verifies the five conclusions of
Theorem~\ref{th:typical}, the sublogarithmic whole-word threshold and
multiplicity bounds of Corollary~\ref{cor:sublog}, and the three claims
of Corollary~\ref{cor:pricing}. It uses positive reduced numerators,
one-based digit positions, and the strict cutoff \(b_j>x\log q\).
For a finite sample, a median has at least half the observations on
each closed side. These conventions are restated independently from
standard library primitives in \code{CheckPaperSemantics.lean}.

Every result of Appendix~\ref{app:inverse} and Corollary~\ref{cor:sublog}
is proved unconditionally in the companion library:
\begin{itemize}
\item Lemma~\ref{lem:conductor}: \code{ConductorMixed.lean};
\item Lemma~\ref{lem:bsg}: \code{WeightedBSG.lean};
\item Lemma~\ref{lem:dense}: \code{DenseRing.lean} and \code{DenseGroup.lean};
\item Lemma~\ref{lem:prime-cover}: \code{PrimeWalkShears.lean} and \code{PrimeTorusCover.lean};
\item Lemma~\ref{lem:tower}: \code{Nonsplit.lean} and \code{NormalLayerTower.lean};
\item Lemma~\ref{lem:smooth-cover}: \code{SquarefreeSmoothCover.lean};
\item Theorem~\ref{thm:flattening} and \eqref{eq:rectangle}: \code{GeneralCRTAssemble.lean},
\code{GeneralBlockSpectrum.lean}, \code{FullModulusCorrelation.lean}, and
\code{FullModulusTransfer.lean};
\item Corollary~\ref{cor:sublog}: \code{SublogMaximum.lean}.
\end{itemize}
The paper uses Gauss mixing to explain the one-sided limit and a
martingale estimate for the small digits; the formal proof derives the
corresponding bounds directly on continued-fraction cylinders.

\begin{samepage}
The complete Lean~4.24.0 formalization (with pinned \code{mathlib4}) and
verification scripts are publicly available at the repository
\begin{quote}\small
\url{https://github.com/zxc676767/fixed-denominator-dedekind-sums}
\end{quote}
(Zenodo archive: \source{https://doi.org/10.5281/zenodo.25764505}{doi:10.5281/zenodo.25764505}).
To build and run the acceptance checks, execute the following commands in
the repository's \code{lean} directory:
\begin{quote}\small
\begin{verbatim}
lake exe cache get
lake build
lake env lean CheckMain.lean
lake env lean CheckPaper.lean
lake env lean CheckPaperSemantics.lean
\end{verbatim}
\end{quote}
\end{samepage}
All verified declarations depend only on the standard Lean kernel axioms
of propositional extensionality (\code{propext}), classical choice
(\code{Classical.choice}), and quotient soundness (\code{Quot.sound}).

\smallskip
\noindent\emph{Acknowledgment.} AI tools assisted in developing the
formal proofs and preparing the manuscript.

\end{document}